\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{balance}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={A three-region obstruction to GHZ embezzlement in completely rational conformal nets},pdfauthor={Mark Gladden},pdfsubject={C124 / DOTG13a}}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\cA}{\mathcal A}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cR}{\mathcal R}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cF}{\mathcal F}
\newcommand{\cK}{\mathcal K}
\newcommand{\cT}{\mathcal T}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\GHZ}{\mathrm{GHZ}}
\newcommand{\vac}{\mathrm{vac}}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\pos}[1]{[#1]_+}
\title{A three-region obstruction to GHZ embezzlement\protect\\ in completely rational conformal nets}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can one fixed state of a critical system on a circle lend a GHZ bit to three adjacent regions with arbitrarily accurate return? For a nontrivial completely rational conformal net, we prove that every normal state in the vacuum representation has a positive error floor when source and output must be returned jointly. The stronger statement is that its optimal local extraction fidelity with $\GHZ_{2^n}$ tends to zero as $n\to\infty$. Operations may use arbitrary regional unitaries and finite product auxiliaries, but no communication or postselection. The proof starts from independent sources at the three contacts, transports their GHZ bound through finite-index inclusions on the same Hilbert space, and restores arbitrarily correlated interiors. For the Ising vacuum, explicit normal fermionic comparison states certify joint-return errors above $0.17760$ for pure outputs and $0.07308$ for general lenders, the latter by a five-round reuse argument. These bounds impose no energy restriction on extraction. We also bracket the best vacuum overlap at comparison energy $0.19$ in a specified real vacuum-multiplier class. The continuum proofs are analytic; the supplied Lean results cover conditional finite-core ingredients only.
\end{abstract}
\vspace{0.7em}
]
\section{Introduction}
Entanglement embezzlement asks whether local operations can produce an entangled auxiliary state while returning the original resource almost unchanged. The finite-dimensional families of van Dam and Hayden established that increasing a catalyst's size can make this possible without communication~\cite{vanDamHayden}. The infinite-system question has a different quantifier: can one \emph{fixed} state accomplish the task to arbitrary accuracy?

For complementary bipartite regions satisfying Haag duality, type-III$_1$ local factors permit universal embezzlement from every normal state~\cite{qftembezzlement}. The three-party problem instead requires three separately controlled regional algebras. Van Luijk, Stottmeister, and Wilming developed the distinction between multipartite embezzling families and states, and constructed multipartite universal embezzling systems~\cite{multipartite}. Their work on critical fermions identifies broad classes of bipartite many-body embezzlers~\cite{critical}. In the published Discussion of Ref.~\cite{critical}, they ask whether a critical system on a ring, subdivided into three intervals, becomes a tripartite universal embezzler in the scaling limit. We settle the fixed-normal-state continuum formulation for a completely rational conformal net in its vacuum representation. A theorem about families of finite critical rings would additionally require control of their scaling limits and admissible operations.

The answer in this setting is negative, and is not limited to the vacuum. For every fixed normal state in the vacuum representation, the best local extraction fidelity with an increasing-dimensional GHZ state tends to zero. Repeating a purported one-bit lender then gives a positive error floor. This conclusion does not follow just from the types of the local factors: the multipartite systems of Ref.~\cite{multipartite} show that the way commuting algebras act together matters. Nor can one invoke a split inclusion between two separated parties. Here all three neighboring pairs touch.

The proof uses a different separation. Removing a small interior interval from each party leaves three \emph{edge} regions, each crossing one original contact. Those edge regions are separated from one another and admit independent normal source states. The finite-network bounds of Renou et al.~\cite{renou} and Neumann et al.~\cite{neumann} then constrain the boundary operations. The two-interval index theory of Kawahigashi, Longo, and M\"uger~\cite{klm}, together with the properly infinite basis theorem presented by Del Vecchio and Giorgetti~\cite{delvecchio}, transports this constraint to the required dual boundary algebras. Finally, product-core averaging and positive-operator domination restore the entire interiors without restricting the physical operations. These structural and finite-network ingredients are established results; their same-representation combination is the point of the argument here.

The quantitative specialization concerns the Ising vacuum. A construction on the full Majorana Fock space supplies normal fermionic comparison states whose finite outputs under local even operations lie in the trace-norm closure of ordinary triangle-network outputs, despite the graded tensor signs. We give certified vacuum overlaps and distinguish the pure-output error floor from two bounds for general lenders, one direct and one obtained by reuse. The comparison references can have finite conformal energy even though no energy bound is imposed on the embezzlement operations. We also bound what this particular reference construction can achieve at a prescribed energy. That last bound is a restriction on a comparison method, not a stronger physical embezzlement obstruction.

The main conclusion concerns the ability to lend a specified entangled target repeatedly with negligible disturbance; it is not a statement that the field has no tripartite entanglement. Likewise, preparation from independent bipartite sources is a network constraint, not biseparability: such sources can produce genuinely multipartite entangled mixed states~\cite{zhou}. What controls the proof is their fidelity ceiling for increasing-dimensional GHZ targets.

Sections~\ref{sec:setting} and~\ref{sec:proof} state and prove the fixed-state obstruction. Section~\ref{sec:boundaries} identifies its boundaries, including an exact comparison reference at index one and changing states that evade a common error floor. Section~\ref{sec:ising} gives the explicit Ising application. Section~\ref{sec:energy} then asks a separate question about the energy efficiency of that reference construction. The verification statement in Section~\ref{sec:verification} distinguishes analytic proofs, arithmetic certificates, and the accepted partial formalization.

\section{Setting and principal result}\label{sec:setting}
Let $\cA$ be a nontrivial local conformal net on $S^1$, with the standard irreducible vacuum axioms, in its separable vacuum representation $\cH$. We assume the split property, strong additivity, circle Haag duality, and finite two-interval index $\mu$. These are the completely rational hypotheses used below~\cite{klm}. Let $I_A,I_B,I_C$ be nonempty open arcs with disjoint interiors whose closures cover the circle. Their three pairwise contact points are distinct. Set
\begin{equation}
 \cM_X=\cA(I_X),\qquad X=A,B,C.
\end{equation}
These algebras commute. There is no common triple junction. All commutants are taken on the stated Hilbert space; $I'$ denotes the interior of the circle complement of $I$, $\vee$ denotes the generated von Neumann algebra, and $\bar\otimes$ denotes the spatial tensor product. A normal state on $B(\cH)$ is a trace-class density operator. The split property guarantees tensor factorizations for intervals with disjoint closures. Strong additivity allows removal of a single interior point without changing the generated interval algebra.

A local extraction uses a finite product ancillary input, unitaries in finite matrix amplifications of the regional algebras, and local discarding. Arbitrary finite-channel dilations are included. Communication, additional shared entangled inputs, and conditioning the claimed output on a successful branch are excluded. There is no bound on energy, circuit depth, or the number of field modes used by an operation. Gaussianity is not required. For finite outputs this is equivalently described by unital completely positive maps into the regional algebras; Appendix~\ref{app:ucp} verifies the finite-auxiliary realization needed here.

For a commuting triple $\cT=(\cT_A,\cT_B,\cT_C)$ and a normal state $\rho$, define
\begin{align}
 \ket{\GHZ_d}&=d^{-1/2}\sum_{j=0}^{d-1}\ket{j,j,j},\\
 G_d&=\ket{\GHZ_d}\bra{\GHZ_d},\\
 q_n^{\cT}(\rho)&=\sup_{\Lambda}\Tr\bigl(G_{2^n}\Lambda(\rho)\bigr).
 \label{eq:qn}
\end{align}
Here $n$ counts GHZ bits: after a local identification, $G_{2^n}=G_2^{\otimes n}$. The source is discarded in the optimization over the local extractions just defined, so $q_n$ measures extraction even when the resource is consumed. Fidelity with a pure target always means its \emph{squared} overlap. We use
\begin{equation}
 D(\rho,\omega)=\tfrac12\norm{\rho-\omega}_1,
 \label{eq:distance}
\end{equation}
or half the norm of the difference of normal functionals on a represented von Neumann algebra.

A GHZ-bit lender returns the complete physical source and the output jointly. If $\mathcal L$ is its channel and $\beta$ its fresh product blank, its error is
\begin{equation}
 \varepsilon=D\bigl(\mathcal L(\rho\otimes\beta),\rho\otimes G_2\bigr).
 \label{eq:lending}
\end{equation}
Local work registers may be discarded. Every such channel can be reused with fresh product work registers, leaving previous outputs untouched. Repetition below is a proof technique: no guarantee on its action on a disturbed intermediate source is assumed. The ideal source in every comparison is the same $\rho$.

\begin{theorem}[Fixed normal states]\label{thm:main}
For every normal state $\rho$ on $B(\cH)$,
\begin{equation}
 \lim_{n\to\infty}q_n^{\cM}(\rho)=0.\label{eq:decay}
\end{equation}
Consequently every lender in \eqref{eq:lending} satisfies
\begin{equation}
 \varepsilon\ge b_{\cM}(\rho):=
 \sup_{n\ge2}\frac{1-q_n^{\cM}(\rho)}{n}>0.
 \label{eq:floor}
\end{equation}
For each $\eta>0$ there is a finite, state-dependent constant $C_{\rho,\eta}$ such that
\begin{equation}
 q_n^{\cM}(\rho)\le\eta+C_{\rho,\eta}2^{-n/2},\qquad n\ge2.
 \label{eq:smoothed}
\end{equation}
Convergence in \eqref{eq:decay} is uniform on every trace-norm compact family of normal states.
\end{theorem}

The constant in \eqref{eq:smoothed} is existential. Neither an unsmoothed exponential bound for every normal state nor a rate depending on $\mu$ alone is asserted. Theorem~\ref{thm:main} concerns fixed states; Section~\ref{sec:boundaries} gives changing normal states in the same representation whose lending errors tend to zero.

Let $\mathcal T_\triangle$ denote finite-dimensional outputs of three independent bipartite sources, one on each edge $AB,BC,CA$, followed by local channels. We call a represented state \emph{operationally triangle-compatible} when every finite-output local extraction belongs to the trace-norm closure of this class. We will also use its closed convex hull $\mathcal N_\triangle$; convexification allows shared randomness. The fidelity bounds below apply to both classes. They do not apply to arbitrary commuting-operator states merely because their parties commute.

For $\mu=1$, the proof also constructs a normal operationally triangle-compatible reference for the full regional algebras; this separate result is stated in Section~\ref{sec:boundaries}. At general finite index we need only a comparison of fidelities, not exact triangle compatibility of the physical state.

\section{From independent boundaries to full regions}\label{sec:proof}
The proof has three representation-sensitive steps: construct an independent-source reference for boundary subalgebras, pass through their finite-index dual inclusions on the same Hilbert space, and restore the interior cores. A source comparison alone does not justify the last two steps.

The roles of the algebras are summarized below; their definitions are given at the point of use. The crucial inclusions are $\cN_X\subset\widehat{\cN}_X\subset\cM_X$ and $\cR_X\subset\widehat{\cN}_X$. The last inclusion, together with a product-core comparison, is what permits operations on the entire region.
\begin{center}\small
\begin{tabularx}{\columnwidth}{@{}lX@{}}
\toprule
Algebra & Role in the proof\\
\midrule
$\cM_X$ & Full physical region $I_X$\\
$\cN_X$ & Two endpoint intervals after removing $K_X$\\
$\widehat{\cN}_X$ & Dual two-interval extension, of index $\mu$\\
$\cF_X$ & Type-I factor containing the interior core\\
$\cR_X$ & Residual algebra after separating $\cF_X$\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Finite outputs and normal domination}
For any fixed extraction, GHZ fidelity is the expectation of a positive contraction. It follows that
\begin{align}
 |q_n^{\cT}(\rho)-q_n^{\cT}(\omega)|&\le D(\rho,\omega),\label{eq:lipschitz}\\
 \rho\le\kappa\omega\quad&\Longrightarrow\quad
 q_n^{\cT}(\rho)\le\kappa q_n^{\cT}(\omega).\label{eq:order}
\end{align}
The latter statement uses the homogeneous extension to positive functionals. The functions $q_n$ are convex and invariant under product regional unitaries. Enlarging the local algebras can only increase them.

We use the established triangle bounds
\begin{align}
 \Tr(G_d\tau)&\le d^{-1/2},&&d\ge3,\label{eq:network}\\
 \Tr(G_2\tau)&\le c,&&c=309/500,
 \label{eq:qubit}
\end{align}
for $\tau\in\mathcal N_\triangle$. Equation~\eqref{eq:network} is the high-dimensional bound of Neumann et al.~\cite[Result 2]{neumann}, related to the source-event inequality of Renou et al.~\cite{renou}. Appendix~\ref{app:network} gives a self-contained elementary proof of the particular bound required here. The sharper qubit bound \eqref{eq:qubit} is imported from Ref.~\cite[Result 1 and Appendix C]{neumann}; we do not re-prove its optimization. Only \eqref{eq:network}, with $d=2^n$ and $n\ge2$, enters the general theorem.

\begin{lemma}[Bounded normal domination]\label{lem:domination}
Let $\cE$ be a $\sigma$-finite von Neumann algebra and $\sigma$ a faithful normal state on $\cE$. Every normal state $\omega$ on $\cE$ is a norm limit of normalized normal states $\omega_j$ satisfying $\omega_j\le\kappa_j\sigma$ for finite $\kappa_j$.
\end{lemma}
\begin{proof}
In a standard representation, let the unit vectors $\xi$ and $\eta$ in the natural positive cone represent $\sigma$ and $\omega$, respectively. Faithfulness makes $\xi$ cyclic and separating, and hence cyclic for $\cE'$. Choose bounded $x_j'\in\cE'$ with $x_j'\xi\to\eta$. The normalized vectors $\eta_j=x_j'\xi/\norm{x_j'\xi}$ define normal states converging in norm to $\omega$. For $a\ge0$,
\begin{equation}
 \omega_j(a)\le
 \frac{\norm{x_j'}^2}{\norm{x_j'\xi}^2}\,\sigma(a).
\end{equation}
This proves the claim without multiplying unbounded Radon--Nikodym derivatives or assuming a type-I representation.
\end{proof}

In particular, if $q_n^{\cT}(\sigma)\le f_n\to0$ for a faithful normal $\sigma$ on $\cE=\bigvee_X\cT_X$, then every normal $\omega$ on $\cE$ obeys
\begin{equation}
 q_n^{\cT}(\omega)\le D(\omega,\omega_j)+\kappa_j f_n.
 \label{eq:faithful-transfer}
\end{equation}
At fixed $j$, this gives $\limsup_{n\to\infty}q_n^{\cT}(\omega)\le D(\omega,\omega_j)$; now let $j\to\infty$. There is no common domination constant over all normal states.

\subsection{Independent sources across the original contacts}
Fix intervals
\begin{equation}
 \overline{K_X}\subset\widetilde K_X,
 \qquad\overline{\widetilde K_X}\subset I_X.
 \label{eq:cores}
\end{equation}
Let $J_X^-,J_X^+$ be the components of $I_X\setminus\overline K_X$, and put
\begin{equation}
 \cN_X=\cA(J_X^-)\vee\cA(J_X^+).
\end{equation}
The interval $E_{AB}$ consists of $J_A^+$, the original $A$--$B$ contact, and $J_B^-$. Define the other edges cyclically. These three edge intervals are separated by the interior cores. Strong additivity and split give
\begin{align}
 \cA(E_{AB})&=\cA(J_A^+)\vee\cA(J_B^-),\\
 \cE:=\bigvee_X\cN_X
 &\simeq\cA(E_{AB})\,\bar\otimes\,
 \cA(E_{BC})\,\bar\otimes\,\cA(E_{CA}).
 \label{eq:edge-split}
\end{align}
This is a normal spatial factorization \emph{between edges}. It does not split the two touching halves of one edge. Take faithful normal states on the three edge factors and their product $\sigma$ through \eqref{eq:edge-split}. This reference is fixed before choosing $n$, the tested state, or the protocol.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.08, every node/.style={font=\small}]
\definecolor{edgeAB}{RGB}{33,97,140}
\definecolor{edgeBC}{RGB}{161,91,36}
\definecolor{edgeCA}{RGB}{42,117,82}
\foreach \a/\b in {-27/87,93/207,213/327}{
 \draw[gray,line width=0.55pt] (\a:2.02) arc (\a:\b:2.02);
}
\node at (30:2.34) {$I_A$};
\node at (150:2.34) {$I_B$};
\node at (270:2.34) {$I_C$};
\draw[edgeAB,line width=1.7pt] (42:1.55) arc (42:138:1.55);
\draw[edgeBC,line width=1.7pt] (162:1.55) arc (162:258:1.55);
\draw[edgeCA,line width=1.7pt] (282:1.55) arc (282:378:1.55);
\foreach \a/\b in {18/42,138/162,258/282}{
 \draw[densely dashed,line width=0.65pt] (\a:1.55) arc (\a:\b:1.55);
}
\foreach \a/\lab in {90/AB,210/BC,330/CA}{
 \fill (\a:1.55) circle (1.6pt);
 \node at (\a:1.82) {$\lab$};
}
\node at (30:1.08) {$K_A$};
\node at (150:1.08) {$K_B$};
\node at (270:1.08) {$K_C$};
\node[edgeAB] at (90:0.58) {$E_{AB}$};
\node[edgeBC] at (210:0.58) {$E_{BC}$};
\node[edgeCA] at (330:0.58) {$E_{CA}$};
\node at (65:1.22) {$J_A^+$};
\node at (115:1.22) {$J_B^-$};
\node at (185:1.22) {$J_B^+$};
\node at (235:1.22) {$J_C^-$};
\node at (305:1.22) {$J_C^+$};
\node at (355:1.22) {$J_A^-$};
\end{tikzpicture}
\caption{Outer arcs mark the physical parties $I_X$. Solid inner arcs are the three edge intervals $E_{AB},E_{BC},E_{CA}$; dots are the actual contacts. Dashed cores $K_X$ lie inside the parties. Each edge includes its contact and the two labeled endpoint intervals. The split is between edges separated by the cores; the touching physical regions are never replaced by separated parties. The proof restores the cores in Section~\ref{sec:restore-cores}.}
\label{fig:geometry}
\end{figure}

\begin{lemma}[Boundary approximation]\label{lem:boundary}
Every finite-output $\cN$-local extraction from $\sigma$ lies in $\overline{\mathcal T_\triangle}$. In particular,
\begin{equation}
 q_n^{\cN}(\sigma)\le2^{-n/2},\qquad n\ge2.
 \label{eq:boundary-bound}
\end{equation}
\end{lemma}
\begin{proof}
Fix a protocol and its finite unitary dilations. Exhaust each of the six endpoint intervals from within, with closures nested in the next interval. Inner continuity and Kaplansky approximation applied to bounded self-adjoint logarithms of the unitaries give bounded strong-* unitary approximants in the resulting endpoint algebras.

Writing $J_s^{(k)}$ for the six nested endpoint intervals, choose split type-I factors with
\begin{equation}
 \cA(J_s^{(k)})\subset F_s^{(k)}\subset\cA(J_s^{(k+1)}).
\end{equation}
At fixed $k$, the six upper intervals have disjoint closures and each remains in its assigned edge. Their intermediate factors commute and have a spatial tensor representation. The restricted reference is a product of three normal bipartite endpoint densities, one per edge. Compress each edge density by a \emph{product} of its two endpoint finite-rank projections, normalize, and let the ranks grow. Normality gives trace-norm convergence. A finite-rank bipartite density alone need not have finite-dimensional local support.

Compressing a local Heisenberg map to its retained input support gives a UCP map with that support projection as identity. Thus the finite input channels are ordinary triangle protocols; the unitaries need not preserve the input supports. Let the endpoint ranks tend to infinity, and then let the interval exhaustion increase. Normality and bounded strong-* convergence imply convergence of every output matrix entry. The output dimension is fixed, so convergence is in trace norm. The bound holds for every original protocol before taking its supremum. No common finite cutoff for the entire operation class is assumed.
\end{proof}
Lemma~\ref{lem:domination} now shows that
\begin{equation}
 q_n^{\cN}(\omega)\longrightarrow0
 \label{eq:all-boundary}
\end{equation}
for \emph{every} normal state on $\cE$, including restrictions of arbitrarily correlated states on the original $B(\cH)$. These states are controlled by the independent reference; they are not themselves identified with independent sources.

\subsection{Finite-index transport on the same Hilbert space}
Define
\begin{equation}
 \widehat{\cN}_X
 =\bigl[\cA(K_X)\vee\cA(I_X')\bigr]'
 =\cA(K_X)'\cap\cM_X.
 \label{eq:dual}
\end{equation}
The equality uses circle Haag duality. This is exactly the dual two-interval algebra for $J_X^-\cup J_X^+$. The two-interval theory gives properly infinite factors and normal expectations with
\begin{equation}
 \cN_X\subset\widehat{\cN}_X,
 \qquad[\widehat{\cN}_X:\cN_X]=\mu.
 \label{eq:index}
\end{equation}
The index is independent of the auxiliary intervals~\cite[Proposition 5 and subsequent rationality results]{klm}. Since $\widehat{\cN}_X\subset\cM_X$, the three dual algebras commute.

The vacuum is cyclic for $\cN_X$, which contains an interval algebra, and separating for $\cM_X$. Hence $\widehat{\cN}_X$ is already standard on the physical Hilbert space. For the minimal-index expectation $E_X$, the properly infinite one-element basis~\cite[Proposition 2.3 and Theorem 2.5]{delvecchio}, taking the adjoint of their reconstruction formula, supplies $v_X$ with
\begin{equation}
 x=E_X(xv_X^*)v_X,\quad
 E_X(v_Xv_X^*)=1,\quad v_X^*v_X=\mu1.
 \label{eq:basis}
\end{equation}
These are established subfactor results, not a finite-dimensional basis analogy. Set $V_X=v_X/\sqrt\mu$ and $V=V_AV_BV_C$; these are fixed isometries. For an ancillary-amplified extraction unitary $U_X$, put
\begin{equation}
 a_X=(E_X\otimes\id)(U_Xv_X^*).
\end{equation}
Complete positivity applied to the Gram block with rows $U_X$ and $v_X$ gives
\begin{equation}
 \begin{pmatrix}1&a_X\\a_X^*&1\end{pmatrix}\ge0,
 \qquad \norm{a_X}\le1.
\end{equation}
Reconstruction gives $U_X=\sqrt\mu\,a_XV_X$. Complete each contraction $a_X$ with a local failure operator $(1-a_X^*a_X)^{1/2}$ and discard the flag. For the transformed input $V\rho V^*$, the three-success contribution to this unconditional $\cN$-local channel is exactly $\mu^{-3}$ times the output of the original $\widehat{\cN}$-local protocol on $\rho$. All other contributions are positive. Testing the unconditional output with the positive GHZ projector therefore gives
\begin{equation}
 q_n^{\widehat{\cN}}(\rho)
 \le\min\{1,\mu^3q_n^{\cN}(V\rho V^*)\}.
 \label{eq:transport}
\end{equation}
The branch is a proof device, not operational postselection. Both $V$ and $\mu^3$ are fixed before optimization. The transformed density remains normal on the same physical $\cH$, so \eqref{eq:all-boundary} implies
\begin{equation}
 q_n^{\widehat{\cN}}(\rho)\longrightarrow0
 \label{eq:dual-decay}
\end{equation}
for every normal $\rho$ on $B(\cH)$. No simultaneous factorized expectation on all three full party algebras is used.

\subsection{Restore the entire local interiors}\label{sec:restore-cores}
The split property provides commuting type-I factors
\begin{equation}
 \cA(K_X)\subset\cF_X\subset\cA(\widetilde K_X)\subset\cM_X.
\end{equation}
Their spatial decomposition yields
\begin{align}
 \cH&\simeq\cH_A^c\otimes\cH_B^c\otimes\cH_C^c\otimes\cH_0,\\
 \cM_X&=B(\cH_X^c)\,\bar\otimes\,\cR_X,
 \qquad \cR_X=\cM_X\cap\cF_X'.
 \label{eq:core-decomposition}
\end{align}
Identities on the other cores are understood. Matrix units of $\cF_X$ and strongly convergent finite corners prove the equality. The residual algebra acts on $\cH_0$, and, on $\cH$,
\begin{equation}
 \cR_X\subset\cA(K_X)'\cap\cM_X=\widehat{\cN}_X.
 \label{eq:residual-inclusion}
\end{equation}
In general $\cN_X\not\subset\cR_X$; the proof needs only the displayed inclusion. Extending any normal residual state $\zeta$ by a product core density and applying \eqref{eq:dual-decay} gives $q_n^{\cR}(\zeta)\to0$.

\begin{lemma}[Product-core equality]\label{lem:product-core}
For any product normal core density $\tau^c=\tau_A\otimes\tau_B\otimes\tau_C$ and normal residual density $\zeta$,
\begin{equation}
 q_n^{\cM}(\tau^c\otimes\zeta)=q_n^{\cR}(\zeta).
 \label{eq:product-core}
\end{equation}
\end{lemma}
\begin{proof}
Ignoring the cores proves one inequality. Conversely, slice each finite-output Heisenberg map $\Phi_X$ by its core state:
\begin{equation}
 \Psi_X=(\tau_X\otimes\id)\circ\Phi_X:M_{2^n}(\mathbb C)\to\cR_X.
\end{equation}
This map is unital and completely positive. Its finite local realization is given in Appendix~\ref{app:ucp}. Productness of $\tau^c$ makes \emph{every joint output matrix element} identical to that of the residual protocol on $\zeta$. The original unitary need not preserve any finite core support; it has been averaged as an output map, not truncated as an operation.
\end{proof}

For a general correlated density $\rho$, choose increasing finite-rank core projections $P_X^{(m)}\uparrow1$ and set
\begin{equation}
 P_m=\bigotimes_XP_X^{(m)}\otimes1_0,\qquad
 \rho_m=\frac{P_m\rho P_m}{\Tr(P_m\rho)}.
\end{equation}
For sufficiently large $m$ the denominator is positive and $\delta_m=D(\rho,\rho_m)\to0$. Let $d_m$ be the product of the three core ranks, $\zeta_m=\Tr_c\rho_m$, and $\tau_m^c$ the product maximally mixed density on those supports. Pinching into the $d_m$ core basis projections gives
\begin{equation}
 \rho_m\le d_m I_c\otimes\zeta_m
 =d_m^2\tau_m^c\otimes\zeta_m.
 \label{eq:pinching}
\end{equation}
Here $I_c$ is the identity on the retained core support. Indeed, pinching dominates $\rho_m/d_m$, and each positive diagonal residual block is bounded by their sum $\zeta_m$. This permits arbitrary core--core and core--residual correlations. It does not use the generally false inequality $P\rho P\le\rho$.

Equations~\eqref{eq:lipschitz}, \eqref{eq:order}, \eqref{eq:product-core}, and \eqref{eq:pinching} imply
\begin{equation}
 q_n^{\cM}(\rho)\le\delta_m+d_m^2q_n^{\cR}(\zeta_m).
 \label{eq:ordered-limit}
\end{equation}
First take $n\to\infty$ at fixed $m$, then $m\to\infty$. This proves \eqref{eq:decay}. The finite rank approximates the input state, not the allowed field operations.

For clarity, the same argument gives the stated smoothed rate with a definite order of choices. Extend $\zeta_m$ by $\tau_m^c$ and let
\begin{equation}
 \omega_m(a)=\Tr\bigl(V(\tau_m^c\otimes\zeta_m)V^*a\bigr),\quad a\in\cE.
\end{equation}
Choose dominated approximants $\omega_{m,j}\le\kappa_{m,j}\sigma$ by Lemma~\ref{lem:domination}. Then
\begin{equation}
 \begin{split}
 q_n^{\cM}(\rho)\le\delta_m+d_m^2\mu^3\bigl[
 D(\omega_m,\omega_{m,j})\\
 {}+\kappa_{m,j}2^{-n/2}\bigr].
 \end{split}
 \label{eq:smoothed-choices}
\end{equation}
Given $\eta>0$, choose $m$ with $\delta_m<\eta/2$, then $j$ with $d_m^2\mu^3D(\omega_m,\omega_{m,j})<\eta/2$. The finite constant $C_{\rho,\eta}=d_m^2\mu^3\kappa_{m,j}$ proves \eqref{eq:smoothed}; neither choice depends on $n$ or on the tested extraction.

\subsection{Return and compactness}
Let $\eta_n$ be the actual state after $n$ repetitions of a lender. Contractivity and the triangle inequality, comparing each step with the ideal unchanged source and all previous GHZ outputs, give
\begin{equation}
 D(\eta_n,\rho\otimes G_2^{\otimes n})\le n\varepsilon.
\end{equation}
No error independence or exact intermediate return is required. Discarding the source and identifying each party's $n$ qubits with $\mathbb C^{2^n}$ gives $q_n^{\cM}(\rho)\ge1-n\varepsilon$, hence \eqref{eq:floor}. Finally, a finite trace-distance net in any compact family, together with \eqref{eq:lipschitz}, makes \eqref{eq:decay} uniform there. This completes Theorem~\ref{thm:main}.

\section{Exact references and the state quantifier}\label{sec:boundaries}
\subsection{The index-one case}
\begin{theorem}[Index-one reference]\label{thm:holomorphic}
If $\mu=1$, there is a normal state $\rho_\triangle$ on the actual vacuum Hilbert space $\cH$ that is operationally triangle-compatible for the full regional algebras $\cM_X$, without global shared randomness.
\end{theorem}
The reference need not be the vacuum, faithful on $B(\cH)$, or finite-energy. Its existence for general finite $\mu>1$ is not established here and is not needed for Theorem~\ref{thm:main}.

If $\mu=1$, then $\widehat{\cN}_X=\cN_X$, so \eqref{eq:residual-inclusion} becomes $\cR_X\subset\cN_X$. Extend the faithful product-edge state $\sigma$ normally to $B(\cH)$. One may do this in the represented standard form: the vacuum is cyclic and separating for $\cE$, since both $\cE$ and its commutant contain an interval algebra. Thus $\sigma$ has a representing vector on $\cH$.

Let $\widetilde\sigma$ be such an extension and $\zeta_0=\Tr_c\widetilde\sigma$. For arbitrary normal product core densities define
\begin{equation}
 \rho_\triangle=\tau_A\otimes\tau_B\otimes\tau_C\otimes\zeta_0.
 \label{eq:holomorphic-state}
\end{equation}
Product-core averaging replaces every full-region finite output by an identical $\cR$-local output. Its coefficients belong to $\cR_X\subset\cN_X$, so the output equals that evaluated in $\sigma$. Lemma~\ref{lem:boundary} puts it in $\overline{\mathcal T_\triangle}$. This proves Theorem~\ref{thm:holomorphic}.

Core replacement need not preserve $\sigma$ on all of $\cE$. It preserves exactly the residual restriction used by the averaged protocol. At $\mu>1$ we have only $\cR_X\subset\widehat{\cN}_X$, and finite-index domination is not exact triangle compatibility. In particular, the main theorem must not be paraphrased as constructing an exact normal triangle reference for every rational net.

\subsection{Changing states can evade a common floor}
The core factors are infinite-dimensional: each contains a nontrivial local type-III factor. In an $M$-dimensional subspace of each core, place the diagonal harmonic catalyst
\begin{equation}
 \ket{\Gamma_M}=H_M^{-1/2}\sum_{j=1}^{M}j^{-1/2}\ket{j,j,j},
 \qquad H_M=\sum_{j=1}^{M}\frac1j.
\end{equation}
Tensor it with a fixed normal residual density. These are normal states on the same physical $\cH$. The local permutation construction inherited from the embezzling-family method~\cite{vanDamHayden,multipartite} lends a GHZ bit with fidelity
\begin{equation}
 F_M=\left[\frac1{H_M}\sum_{j=1}^{M}
 \frac1{\sqrt{2j\ceil{j/2}}}\right]^2\longrightarrow1.
 \label{eq:harmonic}
\end{equation}
The even summands equal $1/j$ and the odd deficits are summable. Consequently the full joint trace error tends to zero. The local permutations belong to the physical core algebras, not to additional shared ancillary systems.

There is therefore no positive floor uniform over all normal states. Such a family cannot be contained in any trace-norm compact set, by Theorem~\ref{thm:main}. No energy estimate for these embedded catalysts is asserted. Bounded-mean-energy families inherit a uniform obstruction only under an explicit compactness hypothesis, such as a positive Hamiltonian with compact resolvent.

\subsection{Other return criteria and partitions}
For pure $\rho$ and unitary protocols whose compared joint output remains pure, the Fubini--Study angle gives the retained stronger general inequality
\begin{equation}
 \varepsilon\ge\sup_{n\ge2}
 \sin\!\left[\frac1n\arccos\sqrt{q_n^{\cM}(\rho)}\right].
 \label{eq:angular}
\end{equation}
Appendix~\ref{app:return} also relates joint return to marginal accuracy. If a possibly mixed final state $\tau_{CS}$ has $D(\tau_C,\rho)\le r$ and $\Tr(G_2\tau_S)\ge1-t$, then
\begin{equation}
 r+2\sqrt t\ge b_{\cM}(\rho).
 \label{eq:marginal}
\end{equation}
Thus allowing source--output correlations does not allow both errors to vanish for a pure GHZ target. The primary error definition remains \eqref{eq:lending}.

A finite partition into at least three consecutive regions inherits the obstruction by grouping into three nonempty consecutive blocks. Within each block, a GHZ target can be compressed locally to one register. This does not address disconnected-party configurations, non-rational nets, different representations, or a higher-dimensional common junction.

\section{Certified bounds for the Ising vacuum}\label{sec:ising}
The qualitative theorem does not supply a numerical floor for an arbitrary rational net. For the Ising net, a concrete fermionic comparison makes the bound explicit. The auxiliary source construction is Gaussian; the physical operations to which the bound applies remain unrestricted even observable operations.

\subsection{A normal reference with the correct source incidence}
Work first on the full chiral Majorana Neveu--Schwarz Fock space $\cF$, with vacuum $\Omega$ and vacuum Hardy projection $P$ on the one-particle space. Use equal thirds, of length $L=2\pi/3$, and real periodic profiles $f_{AB},f_{BC},f_{CA}$ such that
\begin{equation}
 \sum_e f_e(x)^2=1,\qquad
 f_e=0\text{ on the party opposite }e.
 \label{eq:partition}
\end{equation}
The real isometry $h\mapsto(f_eh)_e$ preserves the canonical anticommutation relations (CAR). Pulling back three independent edge vacua gives a quasifree state with covariance
\begin{equation}
 Q=\sum_e M_{f_e}PM_{f_e},
 \label{eq:covariance}
\end{equation}
where $M_f$ denotes multiplication by $f$. The Gaussian formalism is standard~\cite{bravyi}; the support condition \eqref{eq:partition} is the specific source-incidence requirement.

For the profiles below, finite expected physical particle number gives a normal density $\sigma$ in the actual Fock representation. Indeed, finite-mode restrictions with a vacuum tail are Cauchy in trace norm once the omitted occupation sum tends to zero. This is stronger than convergence of local moments. Every allowed even finite-output extraction from $\sigma$ lies in $\overline{\mathcal T_\triangle}$, and hence in $\mathcal N_\triangle$. The grading does not simply disappear: Appendix~\ref{app:parity} gives the local parity-flag simulation that converts the finite fermionic source arrangement into an ordinary triangle network. Normality and fixed-output approximation pass this statement to the continuum.

The target Ising net is the even subnet of one real Majorana field, restricted to its even vacuum sector $\cF_+$~\cite[Sections 2.1--2.2]{bocken}; see also the identification with the Virasoro net at $c=1/2$ immediately before Corollary 3.7 of Ref.~\cite{hillier}. Restriction of a local even-fermion factor to $\cF_+$ is a nonzero normal representation. Its kernel is a weakly closed ideal in a factor, so it is faithful and is a normal isomorphism onto the local Ising algebra. This remains true after finite matrix amplification. Each allowed local Ising unitary therefore lifts to a local even full-Fock unitary. This is a \emph{local} representation statement, not a global equivalence of sectors. We compare the lifted protocol on $\ket\Omega\bra\Omega$ with the normal full-Fock $\sigma$. The latter is not claimed to be supported in $\cF_+$, and conditioning it on global even parity would not preserve the independent-source claim.

\subsection{From vacuum overlap to physical error}
Let $p=\bra\Omega\sigma\ket\Omega$ and suppose $p\ge p_L$. Define
\begin{equation}
 B(p,c)=\pos{\sqrt{(1-c)p}-\sqrt{c(1-p)}}.
 \label{eq:B}
\end{equation}
Monotonicity of fidelity and the triangle inequality for its angle imply
\begin{equation}
 q_1^{\cM}(\ket\Omega\bra\Omega)\le1-B(p_L,c)^2,
 \qquad c=309/500.
 \label{eq:ising-q}
\end{equation}
The one-shot estimates use the imported qubit ceiling from Neumann et al.~\cite[Result 1 and Appendix C]{neumann}. For example, the angle between the extracted vacuum output and $G_2$ is at least $\arccos\sqrt c-\arccos\sqrt{p_L}$ when this is positive. The sine of that angle is precisely \eqref{eq:B}.

The returned source plus target has ideal state $\ket\Omega\bra\Omega\otimes G_2$. Its joint fidelity cannot exceed the output GHZ fidelity. Therefore
\begin{align}
 \varepsilon&\ge B(p_L,c)
 &&\text{if the compared joint output is pure},\label{eq:pure-floor}\\
 \varepsilon&\ge B(p_L,c)^2
 &&\text{for a possibly mixed one-shot output}.
 \label{eq:mixed-floor}
\end{align}
The square-root trace-distance identity is used only in \eqref{eq:pure-floor}. The general-lender bound follows by applying the same comparison to $n$ accumulated bits, using the bound proved in Appendix~\ref{app:network} and the joint-return telescoping argument:
\begin{equation}
 \varepsilon\ge\frac1n B(p_L,2^{-n/2})^2,
 \qquad n\ge2.
 \label{eq:repeat-ising}
\end{equation}
This last inequality is valid for mixed compared outputs. Every lender in Section~\ref{sec:setting} admits this reuse with fresh local work, so it bounds the error of a single invocation as well. It requires neither a separate promise of repeatability nor an assumption about errors being independent. The retained values use $n=5$ and do not require the sharper qubit optimization. Figure~\ref{fig:error-conversion} compares the direct and reuse bounds.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figures/error_bound_conversion.pdf}
\caption{Vacuum-overlap certificates converted into joint-return error bounds. The pure-output and direct mixed-output curves use $c=309/500$. The five-round curve uses $c=2^{-5/2}$ and applies to every allowed lender. The guide marks the near-hat reference. These are lower bounds, not attained errors.}\label{fig:error-conversion}
\end{figure}

\subsection{Two distinct finite-energy witnesses}
For $0<\delta\le1$, define on $0\le t\le1$
\begin{align}
 h_\delta(t)&=\frac{t^2}{t+\delta},\\
 u_\delta(t)&=\frac{h_\delta(1-t)}{h_\delta(t)+h_\delta(1-t)}\notag\\
 &=\frac{(\delta+t)(1-t)^2}{\delta+(1-2\delta)t(1-t)},\\
 \phi_\delta(t)&=\sqrt{u_\delta(t)}.
 \label{eq:regularizer}
\end{align}
Set $f_\delta(x)=\phi_\delta(|x|/L)$ for $|x|\le L$, and zero otherwise, periodically extended. Its three contact-centered translates satisfy \eqref{eq:partition}, since $u_\delta(t)+u_\delta(1-t)=1$. Each profile belongs to $H^1$.

Energy throughout this section is the comparison state's dimensionless mean conformal excitation,
\begin{equation}
 H_0=\sum_{j\ge0}(j+\tfrac12)a_j^*a_j,
 \qquad E_\delta=\Tr(H_0\sigma_\delta),
 \label{eq:energy-convention}
\end{equation}
with circle period $2\pi$ and vacuum energy zero. It is neither preparation work nor an energy restriction on extraction. For these translates,
\begin{equation}
 E_\delta=\frac{9}{8\pi^2}\int_0^1|\phi_\delta'(t)|^2\,dt.
 \label{eq:regularizer-energy}
\end{equation}

\begin{theorem}[Explicit Ising witnesses]\label{thm:ising}
The references \eqref{eq:regularizer} are normal and operationally triangle-compatible for even finite outputs on the full Fock representation. At $\delta=1/50$,
\begin{align}
 0.77897366&<p_\delta<0.77903960,\label{eq:low-overlap}\\
 0.18789516&<E_\delta<0.18813541.
 \label{eq:low-witness}
\end{align}
At $\delta=10^{-10}$,
\begin{align}
 0.78039655&<p_\delta<0.78086812,\label{eq:near-overlap}\\
 0.72700767&<E_\delta<0.72779168.
 \label{eq:near-witness}
\end{align}
The latter witness certifies
\begin{equation}
 q_1^{\cM}(\ket\Omega\bra\Omega)<0.96846,
\end{equation}
and full-joint-return error strictly greater than $0.17760$ for pure compared outputs and $0.07308$ for all allowed lenders. The direct mixed-output conversion alone gives the weaker bound $0.03154$.
\end{theorem}

The two rows in Table~\ref{tab:witnesses} are different states. In particular, the strongest rounded error constants must not be paired with the energy below $0.19$ of the first row. The error bounds concern the target vacuum and remain valid independently of whether the comparison state is physically prepared. Appendix~\ref{app:certificates} retains the full outward-rounded endpoints used for every numerical consequence.

\begin{table*}[t]
\centering\small
\caption{Two comparison references and the certified consequences for the Ising vacuum. All decimal bounds are rounded outwards. $p_L$ is a lower bound on vacuum overlap. Errors concern the complete joint return. The three one-shot columns use the imported qubit ceiling. The stronger five-round bound uses Appendix~\ref{app:network} and applies to general lenders. Consequences use the full certified endpoints, not the abbreviated $p_L$ displayed here.}
\label{tab:witnesses}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Profile parameter & Energy upper & $p_L$ & $q_1$ upper & Pure error lower & Mixed: direct & Mixed: five rounds\\
\midrule
$\delta=1/50$ & $0.18814$ & $0.77897366$ & $0.96906$ & $0.17591$ & $0.03094$ & $0.07275$\\
$\delta=10^{-10}$ & $0.72780$ & $0.78039655$ & $0.96846$ & $0.17760$ & $0.03154$ & $0.07308$\\
\bottomrule
\end{tabular}
\end{table*}

\subsection{The singular limit and what the certificates compute}
As $\delta\downarrow0$, the profile tends to the square-root hat
\begin{equation}
 f_0(x)=\sqrt{1-|x|/L}\quad(|x|\le L),
 \qquad f_0(x)=0\quad(|x|>L).
 \label{eq:hat}
\end{equation}
Its normal state satisfies
\begin{equation}
 0.78040304<p_0<0.78086803.
 \label{eq:hat-overlap}
\end{equation}
It has finite mean particle number but \emph{infinite} energy \eqref{eq:energy-convention}; $f_0\notin H^1$. Finite particle number and tail tightness prove normality, and $\sigma_\delta\to\sigma_0$ in trace norm transfers compatibility. A normal extension of the entire singular CAR embedding to all bounded Fock operators is not assumed.

The overlap certificates use a paired quasifree finite-mode vacuum determinant, then subtract a rigorous omitted-occupation tail. A finite determinant alone is only an upper bound on the full vacuum probability. The $\delta=1/50$ certificate controls Fourier aliases and covariance tails with directed fixed-point arithmetic. For $\delta=10^{-10}$, a finite physical test is transported analytically from the hat, with a separate spectral tail estimate; it is not obtained by resolving the tiny regularization length on a uniform grid. Appendix~\ref{app:certificates} states the exact estimates and parameters. The certificates are reproducible calculations, not Lean proofs.

M\"obius covariance transports the vacuum extraction bounds to any nondegenerate three-arc partition of the circle. The numerical energies above refer only to equal thirds and the specified $H_0$; they are not invariant under that transport.

\section{How much overlap can low-energy source references have?}\label{sec:energy}
The preceding construction makes a second question meaningful: at a fixed comparison energy, how close can these independent-vacuum multiplier references come to the physical vacuum? This is a constrained reference problem, not a restriction on the physical protocols in Theorem~\ref{thm:main}.

\subsection{The class and its physical moments}
For each edge choose a finite-dimensional or separable real copy space $\cK_e$. Let
\begin{equation}
 F\in H^1(S^1;\cK_{AB}\oplus\cK_{BC}\oplus\cK_{CA})
\end{equation}
be real, periodic, of pointwise norm one, with each edge component zero on the opposite party. Every coordinate multiplies a separate independent Neveu--Schwarz vacuum copy. Write $\sigma_F$ for the resulting physical quasifree state, $p(F)=\bra\Omega\sigma_F\ket\Omega$, and $E(F)=\Tr(H_0\sigma_F)$. Profiles may be asymmetric and sign-changing. This class does not include arbitrary source covariances, complex multipliers, nonmultiplication embeddings, or every operationally compatible reference.

Use normalized measure $dx/(2\pi)$ and Fourier coefficients $a_{e,\alpha,k}$. Directly evaluating physical occupations gives
\begin{align}
 n_j&=\sum_{e,\alpha}\sum_{k\ge j+1}|a_{e,\alpha,k}|^2,\\
 E(F)&=\tfrac12\sum_{e,\alpha}\sum_{k\ge1}k^2|a_{e,\alpha,k}|^2
       =\tfrac14\norm{F'}_{L^2}^2,\label{eq:physical-energy}\\
 N(F)&=\sum_{e,\alpha}\sum_{k\ge1}k|a_{e,\alpha,k}|^2
       \le2E(F).
 \label{eq:vector-energy}
\end{align}
Thus finite energy proves normality. For $\bar F=\int F\,dx/(2\pi)$, Parseval gives $n_0=(1-\norm{\bar F}^2)/2$. The vacuum event implies that the first mode is empty, hence
\begin{equation}
 p(F)\le1-n_0=\frac{1+\norm{\bar F}^2}{2}.
 \label{eq:first-mode}
\end{equation}
This relaxation is generally strict; it is not a determinant formula or an assertion of attainability.

\begin{theorem}[Restricted low-energy overlap]\label{thm:energy}
For every source in the above class, including countably many copies,
\begin{equation}
 E(F)\le0.19\quad\Longrightarrow\quad
 p(F)<0.79652.
 \label{eq:upper}
\end{equation}
The same bound holds for convex mixtures with average energy at most $0.19$. Combined with \eqref{eq:low-overlap}--\eqref{eq:low-witness}, it implies, both for the scalar one-copy-per-edge class and for the larger class,
\begin{equation}
 0.77897366\le\sup_{E\le0.19}p<0.79652.
 \label{eq:bracket}
\end{equation}
Within either class, or its average-energy mixtures,
\begin{equation}
 p\ge0.8\quad\Longrightarrow\quad E>0.20622.
 \label{eq:necessary-energy}
\end{equation}
\end{theorem}
The lower endpoint is certified by the explicit state in Theorem~\ref{thm:ising}; it is not an assertion that its overlap equals that endpoint. The upper endpoint is an outer bound, not a newly constructed state. The gap in the bracket is less than $0.018$, but neither an exact optimum nor an improved GHZ error floor follows from this theorem. The full upper endpoint, below $0.796516695$, is recorded in Appendix~\ref{app:dual}.

Figure~\ref{fig:energy-overlap} separates an attained reference certificate from the outer bound on the restricted class.
\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figures/energy_overlap_bounds.pdf}
\caption{Bounds in the real independent-vacuum multiplier class. The curve is the certified Dirichlet-resolvent upper relaxation in Eq.~\eqref{eq:dual-bound}, not an attained frontier. The green point records the $\delta=1/50$ reference using its energy upper and overlap lower bounds. At budget $0.19$, it and the outer bound give the retained bracket. Energies refer to comparison states, not restrictions on physical extraction.}\label{fig:energy-overlap}
\end{figure}

\subsection{A Dirichlet-resolvent certificate}
Let $v\ge0$ be a bounded potential of period $L$. On an edge support $J=(-L,L)$ define the Dirichlet operator
\begin{equation}
 A_v=-\frac{d^2}{dx^2}+v(x),\qquad
 C_v=\ip{1}{A_v^{-1}1}_{J},
 \label{eq:resolvent}
\end{equation}
with the same normalized measure. Each coordinate profile has zero endpoint trace. Quadratic-form Cauchy--Schwarz gives
\begin{equation}
 \left|\int_J f\frac{dx}{2\pi}\right|^2
 \le C_v\int_J(|f'|^2+v|f|^2)\frac{dx}{2\pi}.
\end{equation}
Write $\bar v=\int_{S^1}v\,dx/(2\pi)$. Summing over coordinates, using the pointwise partition and the energy identity \eqref{eq:physical-energy}, gives
\begin{equation}
 p(F)\le\min\left\{1,\frac{1+C_v(4E(F)+\bar v)}2\right\}.
 \label{eq:dual-bound}
\end{equation}
The squared-integral/Dirichlet-form quotient and torsion-resolvent method are classical; see Mugnolo and Pl\"umer~\cite[Introduction, Eq. (1.3)]{torsion}. Here they are used with the source incidence and the physical first-mode inequality, not presented as a new variational principle. The bound is affine in energy, so it also controls average-energy mixtures.

For the potential \eqref{eq:potential} specified in Appendix~\ref{app:dual}, $\bar v=4.764$ and $v\ge1.194$. The exact-rational residual certificate there gives
\begin{align}
 0.1073557137445632&<C_v,\\
 C_v&<0.1073557908351215.
 \label{eq:C-enclosure}
\end{align}
Using the full outward-rounded endpoints recorded in Appendix~\ref{app:dual}, substitution into \eqref{eq:dual-bound} proves \eqref{eq:upper}. Solving the same necessary inequality for $p\ge4/5$ gives $E>0.2062231850107847$, which implies \eqref{eq:necessary-energy}. The residual estimate includes all omitted modes. A finite trial's variational lower bound on $C_v$ would have the wrong direction for proving \eqref{eq:upper}.

\subsection{Minimum energy and attainment boundaries}
For arbitrary contiguous party lengths $\ell_A+\ell_B+\ell_C=2\pi$, the same class satisfies
\begin{equation}
 E(F)\ge\frac\pi{32}\left(\frac1{\ell_A}+\frac1{\ell_B}+\frac1{\ell_C}\right).
 \label{eq:min-energy}
\end{equation}
Equal thirds have minimum $9/64$, attained by scalar sine--cosine profiles. For each fixed finite number of copies, the constrained maximum of $p$ exists whenever the energy budget is at least this minimum. These statements do not establish attainment of the maximum overlap over unbounded copy count. Appendix~\ref{app:copies} proves these statements and the separate countable-copy approximation used above.

\section{Discussion}
The obstruction separates a fixed embezzling state from increasingly effective resource families. Completely rational nets retain enough finite-index control at the boundaries to force $q_n(\rho)\to0$ for every fixed normal state, even though their interior type-I cores accommodate the changing catalysts in Section~\ref{sec:boundaries}. The relevant structure is the joint arrangement of the represented interval algebras, rather than their type alone.

This gives a negative answer to the fixed-normal-state continuum formulation suggested by the three-interval ring question of Ref.~\cite{critical}, under the completely rational hypotheses. It does not by itself decide whether a changing family of finite critical rings embezzles in a joint size-and-accuracy limit. The universal multipartite systems of Ref.~\cite{multipartite}, non-rational theories, disconnected parties, and higher-dimensional common junctions lie outside the argument. The bipartite Gaussian embezzlement mechanism of Kera et al.~\cite{gaussian} also has different hypotheses: our comparison states are Gaussian, while the regional operations being bounded are unrestricted even observable operations.

The results leave three quantitative questions open. The state-dependent constant in \eqref{eq:smoothed} is existential, so an effective vacuum bound for a general rational net needs additional information. The Ising error floors are certified lower bounds, with no matching protocol claimed. Finally, the energy-overlap bracket concerns real multiplication into independent vacuum copies; its first-mode relaxation need not be attainable. Better reference states would improve this method only if their vacuum overlap, compatibility, and normality were established together.

Exact normal triangle compatibility for full regional algebras remains open at general $\mu>1$, including within the Ising even vacuum sector. The comparison inequality \eqref{eq:transport} is sufficient for the obstruction and does not settle that existence problem. Separate supplementary notes record the factorized-expectation obstruction, parity and decoder controls, and resource-cost results.

\section{Verification and reproducibility}\label{sec:verification}
The continuum theorems are analytic results. The accepted Lean endpoint is conditional finite represented-core operational equality: under explicit represented-corner, range, embedding, and locality premises, it proves equality of the complete finite output matrix and of the associated protocol suprema. It also includes the finite-core positive-operator comparison with the exact normalized $d^2$ coefficient and unrestricted residual Hilbert space. These results support algebraic ingredients of Lemma~\ref{lem:product-core} and \eqref{eq:pinching}.

The packet does not instantiate those premises for the conformal net or formalize normality, infinite-core approximation, finite-index transport, the ordered limits, fermionic comparison, or return argument. None of the main continuum theorems is claimed as a Lean theorem. In particular, norm continuity of a positive residual functional does not imply normality. The supplementary verification note identifies the accepted sources, the saved compilation and its subsequent audit reconciliation.

The four primary Python certificates for the hat, the direct regularizer, finite-energy transport, and the Dirichlet dual reproduced their frozen outputs byte-for-byte in the recorded verification run. They use exact rational or outward-rounded arithmetic with analytic infinite tails. Their inputs, checkers, and current receipts accompany the manuscript. This verifies the selected computations, conditional on the analytic formulas, and is distinct from formal verification of the continuum proof. The sharper qubit network ceiling remains an imported result of Ref.~\cite{neumann}.

\balance
\section*{Author contributions and AI use}
Mark Gladden directed the AbPh research workflow and manuscript preparation through EQP AI, an independent research laboratory. AI systems contributed substantively to exploration, derivations, proof drafting, code, literature comparison, criticism, scoped formalization, and writing. Repeated internal reviews, including reviews blinded to earlier evaluations, are AI-assisted controls and are not external human peer review. The supplied record does not establish independent human-specialist verification of every proof. This revision clarifies retained results and restores supporting arguments; it adds no new theorem, optimized numerical constant, or formal-verification claim.

\section*{Acknowledgments and availability}
The author acknowledges van Luijk, Stottmeister, and Wilming for the multipartite formulation and the motivating ring question; Renou and coauthors and Neumann and coauthors for the finite-network bounds; Kawahigashi, Longo, and M\"uger for the conformal-net index framework; and Del Vecchio and Giorgetti for the basis formulation. Other methods are credited where used. Citation does not imply participation or endorsement.

The private supplementary files contain the manuscript and figure sources, certificate checkers and witnesses, a claim-to-source map, and the scoped Lean sources and verification records. A source index identifies the comparison manuscripts. Public deposition of these files is pending.

\clearpage
\onecolumn
\appendix
\numberwithin{equation}{section}
\section{The finite triangle bound}\label{app:network}
We include the elementary specialization needed for \eqref{eq:network}, while attributing the event and GHZ bounds to Refs.~\cite{renou,neumann}. Purify each bipartite source at an endpoint and Schmidt-decompose the three sources. With probability vectors $\lambda_i,\mu_j,\nu_k$, the joint vector is
\begin{equation}
 \ket\Psi=\sum_{i,j,k}\sqrt{\lambda_i\mu_j\nu_k}
 \ket{i,k}_A\ket{i,j}_B\ket{j,k}_C.
\end{equation}
For local effects $0\le A,B,C\le1$, let $a,b,c$ be their individual probabilities and $p$ their joint probability. With compound indices $u=(i,i')$, $v=(j,j')$, and $w=(k,k')$, define
\begin{align}
 X_A(u,w)&=(\lambda_i\lambda_{i'}\nu_k\nu_{k'})^{1/4}A_{ik,i'k'},\\
 X_B(u,v)&=(\lambda_i\lambda_{i'}\mu_j\mu_{j'})^{1/4}B_{ij,i'j'},\\
 X_C(v,w)&=(\mu_j\mu_{j'}\nu_k\nu_{k'})^{1/4}C_{jk,j'k'}.
\end{align}
Then $p=\left|\sum_{u,w}X_A(u,w)(X_BX_C)(u,w)\right|$, since $p$ is a nonnegative probability. Hilbert--Schmidt Cauchy--Schwarz and the product inequality give
\begin{equation}
 p\le\norm{X_A}_{\mathrm{HS}}\norm{X_B}_{\mathrm{HS}}\norm{X_C}_{\mathrm{HS}}.
\end{equation}
No positivity of the realigned matrices is assumed. Put $r_{ik}=\lambda_i\nu_k$. Hermiticity, arithmetic--geometric mean, and $A^2\le A$ imply
\begin{equation}
 \norm{X_A}_{\mathrm{HS}}^2
 =\sum_{s,t}\sqrt{r_sr_t}|A_{st}|^2
 \le\tfrac12\sum_{s,t}(r_s+r_t)|A_{st}|^2
 =\Tr(rA^2)\le a.
\end{equation}
The analogous bounds at $B,C$ yield $p\le\sqrt{abc}$. Effects pulled back through local channels are included.

For a triangle output $\tau$, put $p_i=\bra{iii}\tau\ket{iii}$. Positivity bounds $|\tau_{iii,jjj}|\le\sqrt{p_ip_j}$, and the event inequality gives $p_i\le\sqrt{a_ib_ic_i}$, where $a_i,b_i,c_i$ are output marginal probabilities. Four-factor H\"older therefore gives
\begin{equation}
 \Tr(G_d\tau)\le\frac1d\left(\sum_i\sqrt{p_i}\right)^2
 \le\frac1d\left(\sum_i(a_ib_ic_i)^{1/4}\right)^2
 \le d^{-1/2}.
\end{equation}
This linear fidelity inequality passes to shared-randomness mixtures and trace-norm closure. The nonlinear event inequality itself need not survive shared-randomness mixing. Although the displayed proof also gives a weaker qubit bound, the sharper $309/500$ used in \eqref{eq:qubit} remains the separately imported result of Ref.~\cite{neumann}.

\section{Finite local realization and return comparisons}\label{app:ucp}
Let $\Phi:M_d(\mathbb C)\to\cR$ be unital and completely positive, with $\cR$ a represented von Neumann algebra. Its Choi matrix $C=[\Phi(e_{ij})]$ belongs to $M_d(\cR)$ and is positive. Factor $C=B^*B$ and write $b_{ki}$ for the entries of $B$. Then
\begin{equation}
 \Phi(e_{ij})=\sum_k b_{ki}^*b_{kj},\qquad
 \sum_{k,i}b_{ki}^*b_{ki}=1.
 \label{eq:choi}
\end{equation}
The finite operator column $W\xi=\sum_{i,k}b_{ki}\xi\otimes\ket{i,k}$ is an isometry and realizes $\Phi$ by compressing the designated output operators. For $W:\cH\to\cH^N$, the rectangular Julia completion
\begin{equation}
 \begin{pmatrix} W&I-WW^*\\0&-W^*\end{pmatrix}:
 \cH\oplus\cH^N\longrightarrow\cH^N\oplus\cH
 \label{eq:julia}
\end{equation}
is unitary. For the Choi construction $N=d^2$; padding the $N+1$ auxiliary coordinates to $d(d+1)$ and permuting them identifies the designated $\mathbb C^d$ output factor and a product blank. All entries remain in a finite matrix amplification of $\cR$. Thus slicing out an infinite-dimensional product input core does not introduce an infinite work ancilla. For commuting local coefficient families, products of the coefficients in \eqref{eq:choi} give a positive joint output map without an assumed tensor decomposition of the physical parties.

\subsection{Pure-state angular repetition}\label{app:return}
For a pure catalyst and unitary protocol with pure compared output, let $\theta=\arcsin\varepsilon$ be the one-round vector angle. Unitary invariance, tensoring by ideal untouched registers, and the triangle inequality bound the $n$-round angle by $n\theta$. When $n\theta\le\pi/2$, the joint squared overlap is at least $\cos^2(n\theta)$ and is no larger than the extracted GHZ fidelity. Hence $n\theta\ge\arccos\sqrt{q_n(\rho)}$; if $n\theta>\pi/2$ the same inequality is automatic. This proves \eqref{eq:angular}. It is not a mixed-output trace-distance identity.

For a possibly mixed $\tau_{CS}$, let $p=\Tr[(1\otimes G_2)\tau]$. When $p>0$, projection and normalization produce $\chi_C\otimes G_2$, with $D(\tau,\chi_C\otimes G_2)\le\sqrt{1-p}$. Contractivity also gives $D(\tau_C,\chi_C)\le\sqrt{1-p}$. Therefore
\begin{equation}
 D(\tau,\rho\otimes G_2)\le D(\tau_C,\rho)+2\sqrt{1-p},
\end{equation}
with the zero-$p$ case trivial. Combining with \eqref{eq:floor} proves \eqref{eq:marginal}. For pure $\rho$, the commuting source and output projectors also give joint fidelity at least $1-t_C-t_G$, where $t_C=1-\Tr(\rho\tau_C)$ and $t_G=1-\Tr(G_2\tau_S)$. Thus $t_C+t_G\ge b_{\cM}(\rho)^2$. These implications do not replace the full-joint-return hypothesis in the repeated-channel argument.

\section{Even fermionic sources and ordinary triangle outputs}\label{app:parity}
The graded tensor convention is standard; see, for example, Mortier et al.~\cite[Section 2]{mortier}. The required source-specific sign can be resolved using only incident-source information. Label the six endpoint blocks in edge order by
\begin{equation}
 (0,1,2,3,4,5)=(AB_A,AB_B,BC_B,BC_C,CA_C,CA_A).
\end{equation}
Regrouping them into party order $(0,5;1,2;3,4)$ has sign
\begin{equation}
 S=(-1)^{p_5(p_1+p_2+p_3+p_4)},
\end{equation}
where $p_j\in\{0,1\}$ is the endpoint parity. Each \emph{even source density} commutes with its total source parity. It need not have even-parity support. Resolve the independent total-parity blocks
\begin{equation}
 \beta_{AB}=p_0+p_1,\quad\beta_{BC}=p_2+p_3,\quad
 \beta_{CA}=p_4+p_5\pmod2.
\end{equation}
A direct identity modulo two is
\begin{equation}
 p_5(p_1+p_2+p_3+p_4)
 =p_5p_0+p_5(\beta_{AB}+\beta_{CA}+1)
   +p_4\beta_{BC}+\beta_{BC}\beta_{CA}.
 \label{eq:parity-identity}
\end{equation}
The last term is a scalar phase within a source-parity block and disappears on the density matrix. The first two terms are a local correction at $A$, using its two incident flags. The third is a local correction at $C$, using the $BC$ source flag. Each independent source can distribute its own flag to its endpoints. No common global random variable, communication, or postselection is needed. Local even observables have cancelling external Jordan--Wigner strings. Consequently the finite even-source fermionic output has an exact ordinary triangle realization.

For the continuum multiplier references, fix a finite-output protocol and its finitely many local amplified unitaries. Approximate each strongly-* by even unitaries in finite-mode local CAR algebras: take a bounded self-adjoint logarithm, apply Kaplansky density in the even algebra, and exponentiate. Under the one-particle isometry, the finitely many local modes span finite spaces at the two incident endpoints of each edge source. The support condition excludes opposite-party modes. Enlarge each odd-dimensional endpoint space by one orthogonal real mode in the same endpoint support. This leaves the approximating observables unchanged and gives each endpoint a finite Fock parity grading. The independent source vacua restrict to independent even finite-dimensional source densities on these spaces, so the flag construction above applies to every approximating output.

Normality of the physical Fock reference passes every output matrix entry to the limit. Since the output dimension was fixed first, convergence is in trace norm and the output belongs to $\overline{\mathcal T_\triangle}$. This argument does not require a normal extension of the CAR embedding to every bounded Fock operator, or identify the entire physical regional representation with a spatial triangle. Conditioning the reference on a global parity sector is not part of the construction.

\section{Normality and the overlap certificates}\label{app:certificates}
\subsection{Physical occupation tails}
For the three translates of a real even scalar profile, let
\begin{equation}
 a_k=\frac1{2\pi}\int_{-\pi}^{\pi}f(x)e^{-ikx}\,dx,
 \qquad a_{-k}=a_k\in\mathbb R.
\end{equation}
The expected occupation in physical modes $j\ge m$ is
\begin{equation}
 \tau_m=3\sum_{k>m}(k-m)a_k^2.
 \label{eq:tau}
\end{equation}
A finite total occupation sum makes $\tau_m\to0$. Let $\gamma_m$ be the first-$m$-mode density with vacuum placed on the remaining modes. For $r\ge m$, projection of $\gamma_r$ onto an empty tail beyond $m$ fails with probability at most $\tau_m$. Gentle projection, followed by comparison with its first-$m$ marginal, gives
\begin{equation}
 \norm{\gamma_r-\gamma_m}_1\le2\sqrt{\tau_m}+\tau_m.
\end{equation}
The trace-norm limit is a normal density on the original Fock space realizing all finite CAR moments. This is an occupation-tightness argument, rather than just weak convergence of local expectations.

To fix the covariance convention, let $b_j$ denote the physical annihilator in mode $j+1/2$ (the operator denoted $a_j$ in \eqref{eq:energy-convention}; $a_k$ in this appendix is a Fourier coefficient). Define
\begin{equation}
 (N_m)_{jk}=\operatorname{Tr}(\sigma b_j^*b_k),\qquad
 (\Delta_m)_{jk}=\operatorname{Tr}(\sigma b_jb_k).
\end{equation}
For these real, reflection-symmetric profiles, $N_m^T=N_m$ and $\Delta_m^T=-\Delta_m$, with both matrices real. For $0\le j,k<m$,
\begin{align}
 (N_m)_{jk}&=3\mathbf1_{j-k\equiv0\ (3)}\sum_{t\ge0}a_{j+t+1}a_{k+t+1},\\
 (\Delta_m)_{jk}&=\frac32\mathbf1_{j+k+1\equiv0\ (3)}
 \sum_{t\ge0}\left(a_{|j-t|}a_{k+t+1}-a_{|k-t|}a_{j+t+1}\right).
 \label{eq:paired-covariances}
\end{align}
The finite empty-marginal probability is the paired Gaussian expression
\begin{equation}
 p_m=\det(I-N_m+\Delta_m),\qquad p_m-\tau_m\le p_\vac\le p_m.
 \label{eq:det-tail}
\end{equation}
Here is the convention-specific determinant reduction. Put $x_j=b_j+b_j^*$ and $y_j=b_j-b_j^*$. The off-diagonal $xx$ and $yy$ contractions vanish, while
\begin{equation}
 R_{ij}:=\langle y_i x_j\rangle=\delta_{ij}-2N_{ij}+2\Delta_{ij},
 \qquad 1-b_j^*b_j=(1+y_jx_j)/2.
\end{equation}
Wick expansion~\cite[Section IV]{bravyi} of a product of distinct $y_jx_j$ gives the corresponding principal minor of $R$. Summing all principal minors in the empty-mode projector therefore yields $p_m=2^{-m}\det(I+R)=\det(I-N_m+\Delta_m)$. General complex covariances require the full Pfaffian formula; this real reduction is sufficient for the stated certificates. In particular, discarding $\Delta_m$ is not justified. The inequalities in \eqref{eq:det-tail} follow because the finite-vacuum projector minus the full-vacuum projector is bounded by the omitted particle number.

\subsection{Hat profile and trace-norm approximation}
For \eqref{eq:hat}, $a_0=4/9$, and for $k\ge1$, writing $q=kL$,
\begin{equation}
 a_k=\frac1{\pi k}\operatorname{Im}\left(e^{iq}\int_0^1e^{-iqu^2}\,du\right),
 \qquad |a_k|\le C_0 k^{-3/2},\quad
 C_0=\frac{\sqrt6}{4\pi}+\frac1{\pi L}<0.346906.
 \label{eq:hat-fourier}
\end{equation}
The integral follows by integration by parts and the substitution $u=\sqrt{1-x/L}$. The bound makes the occupation sum finite; the square-root endpoint derivative is not square integrable, so the energy diverges. The primary 55-place integer-directed certificate uses $m=64$ physical modes, covariance sums through $T=4096$, and occupation sums through $K=16384$, with analytic tails beyond both. Its full outward enclosure is
\begin{align}
 p_0&\ge0.7804030456308879454811759135183320392286129354141438934,\\
 p_0&\le0.7808680238954911691019736850973171692602937043762790998.
 \label{eq:full-hat}
\end{align}
The stronger higher-resolution retained run is not used for the headline constants.

For the regularizers \eqref{eq:regularizer}, differentiation gives the uniform estimate $|\phi_\delta'(t)|\le6/\sqrt{1-t}$. Hence their derivatives are uniformly bounded in $L^{4/3}$, giving, by the Fourier $L^{4/3}$--$\ell^4$ estimate and Cauchy--Schwarz, a common occupation-tail bound of the form $\tau_{\delta,m}\le C/\sqrt m$. Uniform profile convergence implies operator-norm convergence of covariances and convergence of every fixed finite Gaussian marginal. Choose $m$ first and then $\delta$ to obtain $\norm{\sigma_\delta-\sigma_0}_1\to0$. This proves normal-state convergence and transfers fixed-output compatibility; it does not assert finite energy for the limit or a normal extension of every embedding on all bounded operators.

\subsection{Direct finite-energy certificate}
Let $v_0=t(1-t)$, $A=\delta(1+\delta)$, and $B=1-2\delta$. The symmetric derivative integrand is
\begin{equation}
 e_\delta(t)=\frac{|\phi_\delta'(t)|^2+|\phi_\delta'(1-t)|^2}{2}
 =\frac{(2A+Bv_0)^2}{8(A+v_0)(\delta+Bv_0)^2}.
\end{equation}
For $0<\delta\le1/2$ it is nonincreasing on $[0,1/2]$. Consequently
\begin{equation}
 E_\delta=\frac9{4\pi^2}\int_0^{1/2}e_\delta(t)\,dt
 \label{eq:energy-rectangles}
\end{equation}
is enclosed by right and left endpoint rectangle sums on an exact grid approximately uniform in $\log(t+\delta)$. Directed integer arithmetic encloses all rational operations and $\pi$; floating quadrature is not used for the certified bound.

At $\delta=1/50$, the exact profile is concave, with $\phi'(0)=0$ and $\phi'(1-)=-\sqrt{51}$. Including both endpoint derivative jumps gives
\begin{equation}
 |a_k|\le Ck^{-2},\qquad C=\frac{3\sqrt{51}}{\pi^2}.
\end{equation}
For an $N$-point discrete Fourier transform and $|k|\le K<N/2$, absolute summability gives the alias identity and bound
\begin{equation}
 \widetilde a_k=\sum_{r\in\mathbb Z}a_{k+rN},\qquad
 |\widetilde a_k-a_k|\le\frac{\sqrt{51}}{(N-K)^2}.
 \label{eq:alias}
\end{equation}
The primary calculation uses $N=49152$, $m=64$, $T=4096$, and $K=8192$. Omitted normal covariance terms are bounded by $C^2/T^3$, anomalous terms by $C^2/(T-m)^3$, and the occupation tail beyond $K$ by $3C^2/(2K^2)$. Interval elimination retains all entry errors and rejects an uncertified pivot. The resulting full physical probability and energy bounds are
\begin{align}
 p_{1/50}&\in[0.7789736678439161247539591313571545688974040774426005237,\notag\\
 &\hspace{3em}0.7790395921461110990412492954878118480515892415317726421],\\
 E_{1/50}&\in[0.1878951631653334872191891187308198321319293291175757479,\notag\\
 &\hspace{3em}0.1881354043486591774238572645818178974009147063987145932].
 \label{eq:full-low}
\end{align}

\subsection{Near-hat finite-test transport}
A microscopic grid is unnecessary for $\delta=10^{-10}$. The exact profile difference implies
\begin{equation}
 |\phi_\delta(t)-\phi_0(t)|^2\le\min\{\delta,\delta^2/(1-t)\}.
\end{equation}
For a normalized Fourier mode $e$ and the common source isometries $V_\delta,V_0$, this gives
\begin{equation}
 \norm{(V_\delta-V_0)e}\le s_\delta:=\delta\sqrt{2(1+\log(1/\delta))}.
\end{equation}
The CAR norm bound and telescoping of the $m$ empty-mode projections imply
\begin{equation}
 |p_{\delta,m}-p_{0,m}|\le2ms_\delta,\qquad
 |a_{\delta,k}-a_{0,k}|\le c_\delta:=4\delta/3.
\end{equation}
Projections from different embeddings need not commute for this telescoping estimate. For any analytic spectral split $K>m$, weighted $\ell^2$ comparison and the energy tail yield
\begin{equation}
 \tau_{\delta,m}\le
 \left(\sqrt{\tau_{0,m}}+c_\delta\sqrt{\frac{3(K-m)(K-m+1)}2}\right)^2
 +\frac{2E_\delta}{K+1}.
 \label{eq:transport-tail}
\end{equation}
Use the retained hat marginal and tail enclosures, $m=64$, $\delta=10^{-10}$, and $K=450000$. Equations~\eqref{eq:det-tail} and \eqref{eq:transport-tail}, with \eqref{eq:energy-rectangles}, prove the overlap and energy enclosures \eqref{eq:near-overlap}--\eqref{eq:near-witness}. Here $K$ is an analytic split in a tail estimate, not a claim that a 450,000-mode determinant was computed.

At $\delta=10^{-10}$ the full outward-rounded intervals are
\begin{align}
 p_{10^{-10}}&\in[0.7803965500349617630306530873875819328868408857425532774,\notag\\
 &\hspace{3em}0.7808681126242397950286716793365863672101568841338187862],\label{eq:full-near-overlap}\\
 E_{10^{-10}}&\in[0.7270076763979627587228604822328557077693617462881535300,\notag\\
 &\hspace{3em}0.7277916772344888808179881405484325148251580358158846274].\label{eq:full-near-energy}
\end{align}
The lower endpoint in \eqref{eq:full-near-overlap} is the $p_L$ used in the following error conversions.

Applying \eqref{eq:B} and \eqref{eq:repeat-ising} to the exact lower endpoint gives
\begin{equation}
 B(p_L,309/500)>0.1776007866476582,\qquad
 \tfrac15 B(p_L,2^{-5/2})^2>0.0730826146824566.
\end{equation}
These are conservative certified lower bounds, not optimized attainable errors.

\section{Energy geometry and source-copy limits}\label{app:copies}
\subsection{Minimum energy}
At each contact, continuity and the opposite-party zeros force the unit vector $F$ into that contact's edge block. A party therefore joins unit vectors in orthogonal blocks. Its spherical path length is at least $\pi/2$; Cauchy--Schwarz bounds its Dirichlet energy by $(\pi/2)^2/\ell_X$. Summing and multiplying by $1/(8\pi)$ proves \eqref{eq:min-energy}. Equal thirds have minimum $9/64$. To see attainment explicitly, choose one fixed unit vector in each edge block. On a party arc with normalized arclength $t=s/\ell_X\in[0,1]$, join its two incident edge vectors $u_-$ and $u_+$ by
\begin{equation}
 F(t)=\cos(\pi t/2)u_-+\sin(\pi t/2)u_+.
\end{equation}
These paths fit continuously at the contacts and attain \eqref{eq:min-energy}. Equality requires constant-speed shortest quarter circles, so constant orthogonal rotations of the edge-copy coordinates give the same physical covariance.

\subsection{Attainment at fixed finite copy count}
For each \emph{fixed finite} number of coordinates, the maximum of $p$ under $E\le E_*$ exists when $E_*\ge9/64$ in equal thirds. Bounded $H^1$ sequences have uniformly convergent subsequences, with weakly lower-semicontinuous energy and preserved support and partition constraints. Finite covariance marginals converge, and the uniform tail
\begin{equation}
 \Pr(\text{a particle in a mode }j\ge m)
 \le\frac{E_*}{m+1/2}
 \label{eq:energy-tail}
\end{equation}
makes the full normal states converge in trace norm. Vacuum probability is therefore continuous. This is not an attainment theorem for a union with unbounded copy count.

\subsection{Countable-copy approximation}
Let $P_r$ increase through finite coordinate projections respecting the three edge blocks. The continuous image of a Hilbert-valued $H^1$ profile on the compact circle is compact, so $P_rF\to F$ uniformly, while $P_rF'\to F'$ in $L^2$. For large $r$ define
\begin{equation}
 F_r(x)=\frac{P_rF(x)}{\norm{P_rF(x)}}.
\end{equation}
It preserves both the unit-norm partition and every opposite-party zero. Differentiating the normalization, using $\operatorname{Re}\ip{F}{F'}=0$, proves $F_r\to F$ in $H^1$. Covariances and fixed finite Gaussian marginals converge. A common energy bound and \eqref{eq:energy-tail} upgrade this to trace-norm convergence of the full physical normal states. Every fixed even finite output is therefore a limit of compatible finite-copy outputs. The upper-bound argument itself also passes directly through the nonnegative sums over coordinates. Neither passage supplies a maximum over unbounded coordinate dimension.

\section{An exact-rational resolvent enclosure}\label{app:dual}
The certificate uses the following exact rational-decimal potential:
\begin{align}
 v(x)={}&4.764-1.530\cos3x-0.816\cos6x\notag\\
       &-0.454\cos9x-0.278\cos12x\notag\\
       &-0.186\cos15x-0.132\cos18x\notag\\
       &-0.098\cos21x-0.076\cos24x.
 \label{eq:potential}
\end{align}
It satisfies $v\ge1.194$ and has mean $\bar v=4.764$.

For the even forcing and potential in \eqref{eq:resolvent} and \eqref{eq:potential}, the solution lies in the even Dirichlet subspace. This computational symmetry imposes no symmetry on the physical profiles. An orthonormal basis in normalized measure is
\begin{equation}
 e_j(x)=\sqrt3\cos(k_jx),\quad k_j=\frac{3(2j+1)}4,\quad
 \ip{1}{e_j}=\frac{\sqrt3}{\pi}d_j,\quad d_j=\frac{(-1)^j}{k_j}.
\end{equation}
Multiplication by $\cos(3hx)$ sends $j$ to $j\pm2h$, folding a negative index $t$ to $-t-1$, with coefficient $1/2$. Hence the matrix $A$ of $A_v$ is rational and finite-band.

A frozen rational vector $w$ of length $N$ defines $u=(\sqrt3/\pi)\sum_jw_je_j$. It need not solve the Galerkin equations. Completing the square in the full operator gives
\begin{equation}
 C_v=2\ip1u-\ip u{A_vu}
 +\ip{1-A_vu}{A_v^{-1}(1-A_vu)}.
\end{equation}
Since $A_v\ge D$, with $D$ the Dirichlet Laplacian, $A_v^{-1}\le D^{-1}$. Put $a=2d\cdot w-w\cdot Aw$ and $r=d-Aw$. If the potential has $H$ harmonics and $J=N+2H$, then $r_j=d_j$ for $j\ge J$. Therefore
\begin{equation}
 \frac3{\pi^2}a\le C_v\le\frac3{\pi^2}
 \left(a+\sum_{j<J}\frac{r_j^2}{k_j^2}
 +\frac{16}{243(J-1/2)^3}\right).
 \label{eq:residual-certificate}
\end{equation}
The last term bounds $\sum_{j\ge J}k_j^{-4}$ by an explicit integral. It includes infinitely many omitted residual modes, rather than truncating them to zero.

The primary witness has $N=64$, $H=8$, and $J=80$. Every finite operation uses exact rational arithmetic. Machin's formula, with alternating arctangent remainder bounds, encloses $\pi$; final decimal endpoints are rounded outwards. The frozen vector, potential coefficients, and a standard-library-only checker are included in the review package. The witness SHA-256 is
\begin{center}\small\texttt{5a17ae9ca00d0077a154c0224abae3780e5957c8a7e20c2e6ebdecc15c846865}.\end{center}
The resulting \eqref{eq:C-enclosure} implies Theorem~\ref{thm:energy}. A poor trial vector would merely enlarge the residual bound. No unverified optimizer-success assumption, physical field cutoff, or finite-mode limit is part of the certificate.

For reproducibility, the complete outward-rounded endpoints used in the main-text consequences are
\begin{align*}
0.107355713744563215002194437895733937&\le C_v
 \le0.107355790835121446347847319327374307,\\
p(F)&\le0.796516694286605434812754295982207834
 &&(E(F)\le0.19),\\
E(F)&\ge0.206223185010784726776707562502810861
 &&(p(F)\ge0.8).
\end{align*}
The shorter decimal displays in Section~\ref{sec:energy} are rounded outwards from these certificates.

\clearpage

\end{document}